\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathsf N}
\newcommand{\W}{\mathsf W}
\newcommand{\SE}{\mathsf{SE}}
\newcommand{\E}{\mathsf E}
\newcommand{\Ss}{\mathsf S}
\newcommand{\NW}{\mathsf{NW}}
\newcommand{\C}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\begin{document}
\title{An involution on double-tandem walks}
\hypersetup{pdftitle={An involution on double-tandem walks},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
A double-tandem walk is a planar lattice walk with steps N, W, SE and their opposites S, E, NW. We prove a conjecture of Bousquet-M\'elou, Fusy, and Raschel: there is a length-preserving involution on these walks that exchanges $x_{\mathrm{start}}-x_{\min}$ and $y_{\mathrm{end}}-y_{\min}$ and preserves $y_{\mathrm{start}}-y_{\min}$, $x_{\mathrm{end}}-x_{\min}$, and the number of steps in $\{\mathrm N,\mathrm W,\mathrm{SE}\}$. The involution can be chosen to preserve, for every $i$, whether the $i$-th step is in $\{\mathrm N,\mathrm W,\mathrm{SE}\}$. The proof expresses the number of walks with given values of the four statistics as a sum of numbers of quadrant walks that start at the origin, and the symmetry is visible in this formula. The existence of the involution and the formula are formalized in Lean~4.
\end{abstract}

\section{Introduction}
A \emph{double-tandem walk} is a finite sequence of steps from
\[
 \N=(0,1),\quad \W=(-1,0),\quad \SE=(1,-1),\qquad \E=(1,0),\quad \Ss=(0,-1),\quad \NW=(-1,1).
\]
We say that $\N,\W,\SE$ are steps of \emph{class}~$1$ and that $\E,\Ss,\NW$ are steps of class~$2$. The \emph{class sequence} of a walk of length $n$ is the word in $\{1,2\}^n$ of the classes of its steps. Let $x_{\min}$ and $y_{\min}$ be the smallest abscissa and the smallest ordinate of the points of the walk, including the two end points, and let
\[
 a=x_{\mathrm{start}}-x_{\min},\qquad b=y_{\mathrm{start}}-y_{\min},\qquad c=x_{\mathrm{end}}-x_{\min},\qquad d=y_{\mathrm{end}}-y_{\min}.
\]
These numbers do not depend on the starting point. If the walk is translated so that $x_{\min}=y_{\min}=0$, then it is a walk in the quadrant $\{x,y\ge0\}$ from $(a,b)$ to $(c,d)$ that touches both coordinate axes.

Bousquet-M\'elou, Fusy, and Raschel \cite[Section~7.2]{bmfr} used bipolar orientations to construct an involution on the walks with steps $\N,\W,\SE$ that exchanges $a$ and $d$ and preserves the length, $b$, and $c$. They conjectured that such an involution exists on all double-tandem walks and that it can be chosen to preserve the number of steps in $\{\N,\W,\SE\}$ \cite[Section~3.3, and the remark with equation~(54) in Section~7.2]{bmfr}. We prove this in the following form.

\begin{theorem}\label{thm:main}
There is an involution on the set of double-tandem walks that preserves the class sequence, $b$, and $c$ and exchanges $a$ and $d$. There is also an involution that preserves the class sequence, $a$, and $d$ and exchanges $b$ and $c$.
\end{theorem}

The theorem follows from a formula. For a word $t$ in the letters $1,2$ let $D_t(a,b,c,d)$ be the number of walks with class sequence $t$ and with the given values of the four statistics. Let $N_t(p,q)$ be the number of walks with class sequence $t$ that start at the origin, stay in the quadrant, and end at the point $(q,p)$. Thus $N_t(p,q)=D_t(0,0,q,p)$. We put $N_t(p,q)=0$ if $p<0$ or $q<0$.

\begin{theorem}\label{thm:formula}
For all $a,b,c,d\ge0$,
\[
 D_t(a,b,c,d)=\sum_{i=0}^{\min(b,c)}N_t(a+d+i,\;b+c-2i)+\sum_{j=1}^{\min(a,d)}N_t(a+d-2j,\;b+c+j).
\]
\end{theorem}

The right side depends only on $a+d$, $b+c$, $\min(a,d)$, and $\min(b,c)$. Hence
\begin{equation}\label{eq:sym}
 D_t(a,b,c,d)=D_t(d,b,c,a)=D_t(a,c,b,d),
\end{equation}
and Theorem~\ref{thm:main} follows: the sets of walks counted by the first two terms are in bijection; choose a bijection for every $t,b,c$ and $a<d$, use its inverse for $a>d$, and use the identity for $a=d$. The second involution is obtained in the same way. In Section~\ref{sec:explicit} we describe both involutions without any choice.

For $a=b=0$ the first equality in \eqref{eq:sym} gives the following refinement of a known result \cite[Section~3.3]{bmfr}, for which bijections were given by Yeats and by Chyzak and Yeats; see \cite{bmfr,chyzakyeats}.

\begin{corollary}
Let $t$ be a class sequence and let $i,j\ge0$. The walks with class sequence $t$ from the origin to $(i,j)$ in the quadrant are equinumerous with the walks with class sequence $t$ that start at the origin, stay in the half-plane $y\ge0$, end at $(i-j,0)$, and have smallest abscissa $-j$.
\end{corollary}
\begin{proof}
The first set has $(a,b,c,d)=(0,0,i,j)$ and the second set has $(a,b,c,d)=(j,0,i,0)$.
\end{proof}

A record with the title ``Colour-preserving double-tandem involution'' by Zixuan He was posted on Zenodo in December 2026 (\url{https://zenodo.org/records/24797027}). Zenodo removed it on 18 December 2026. The summary shown by a search engine says that it gives an involution of the kind asked for in \cite{bmfr} on every finite word. We could not see the text, and we do not know its argument. The present note was written independently of it.

\section{Proof of the formula}\label{sec:proof}
We use basic facts about crystals of type $A_2$; see \cite{bumpschilling}. We write $\eps_1,\eps_2,\varphi_1,\varphi_2$ for the usual string lengths and $B(p,q)$ for the connected crystal whose highest weight element $u$ has $\varphi_1(u)=p$ and $\varphi_2(u)=q$. The steps of class $1$ form the crystal $B(1,0)$ and the steps of class $2$ form the crystal $B(0,1)$ by
\[
 \N\xrightarrow{\,1\,}\SE\xrightarrow{\,2\,}\W,\qquad\qquad \E\xrightarrow{\,2\,}\NW\xrightarrow{\,1\,}\Ss .
\]
An arrow with label $1$ changes the increment of the ordinate from $+1$ to $-1$, and an arrow with label $2$ changes the increment of the abscissa from $+1$ to $-1$. A step without an outgoing or incoming arrow of label $1$ does not change the ordinate, and similarly for label $2$ and the abscissa.

The walks with class sequence $t$ are the elements of a tensor product of crystals $B(1,0)$ and $B(0,1)$. We use the convention for tensor products in which $\eps_1$ and $\varphi_1$ are computed as follows. Read the walk from the start to the end, regard every step with ordinate increment $+1$ as an opening parenthesis and every step with ordinate increment $-1$ as a closing parenthesis, and match parentheses in the usual way. Then $\eps_1$ is the number of unmatched closing parentheses and $\varphi_1$ is the number of unmatched opening parentheses. This is Kashiwara's convention; in \cite{bumpschilling} the factors of a tensor product are written in the opposite order. The number of unmatched closing parentheses is $y_{\mathrm{start}}-y_{\min}$, and the number of unmatched opening parentheses is $y_{\mathrm{end}}-y_{\min}$. The same holds for the label $2$ and the abscissa. Therefore
\begin{equation}\label{eq:strings}
 (a,b,c,d)=(\eps_2,\eps_1,\varphi_2,\varphi_1).
\end{equation}
The tensor product is a disjoint union of crystals $B(p,q)$. Every component contains exactly one highest weight element, that is, an element with $\eps_1=\eps_2=0$. By \eqref{eq:strings} these are the walks with $a=b=0$, and such a walk lies in a component isomorphic to $B(p,q)$ if and only if $d=p$ and $c=q$. So the number of components isomorphic to $B(p,q)$ is $N_t(p,q)$.

For $p,q\ge0$ let $\C(p,q)$ be the set of all $(a,b,c,d)$ with $a,b,c,d\ge0$ such that
\begin{align}
 &(p,q)=(a+d+i,\;b+c-2i)\quad\text{for some } 0\le i\le\min(b,c),\quad\text{or}\label{eq:c1}\\
 &(p,q)=(a+d-2j,\;b+c+j)\quad\text{for some } 1\le j\le\min(a,d).\label{eq:c2}
\end{align}
Theorem~\ref{thm:formula} follows from the next lemma, since every component isomorphic to $B(p,q)$ contributes to $D_t(a,b,c,d)$ one walk if $(a,b,c,d)\in\C(p,q)$ and no walk otherwise. For given $(a,b,c,d)$ the pairs $(p,q)$ in \eqref{eq:c1} and \eqref{eq:c2} are distinct, since $p\ge a+d$ increases with $i$ in \eqref{eq:c1} and $p<a+d$ decreases with $j$ in \eqref{eq:c2}.

\begin{lemma}\label{lem:comp}
The map $(\eps_2,\eps_1,\varphi_2,\varphi_1)$ is a bijection from $B(p,q)$ to $\C(p,q)$.
\end{lemma}
\begin{proof}
The elements of $B(p,q)$ are the semistandard tableaux with rows of length $p+q$ and $q$ and entries in $\{1,2,3\}$, where $1,2,3$ stand for $\N,\SE,\W$. Such a tableau is given by integers $x,y,z$ with
\begin{equation}\label{eq:gt}
 p+q\ge x\ge q\ge y\ge0,\qquad x\ge z\ge y .
\end{equation}
The first row consists of $z$ entries $1$, $x-z$ entries $2$, and $p+q-x$ entries $3$. The second row consists of $y$ entries $2$ and $q-y$ entries $3$. The crystal structure is that of the word obtained by reading each row from right to left, the first row first:
\[
 3^{p+q-x}\,2^{x-z}\,1^{z}\,3^{q-y}\,2^{y}.
\]
We compute $(a,b,c,d)=(\eps_2,\eps_1,\varphi_2,\varphi_1)$. For the label $1$ the entries $1$ are opening, the entries $2$ are closing, and the entries $3$ are ignored. Since $y\le z$, this gives $b=x-z$ and $d=z-y$. For the label $2$ the entries $2$ are opening, the entries $3$ are closing, and the entries $1$ are ignored. Hence
\[
 a=p+q-x+\max(0,\,q-y-b),\qquad c=y+\max(0,\,b-(q-y)).
\]

Suppose that $b\ge q-y$, and put $i=b-(q-y)$. Then $a=p+q-x$, $c=y+i$, and
\[
 a+d+i=p+q-x+z-y+x-z-q+y=p,\qquad b+c-2i=(b-i)+(c-i)=(q-y)+y=q .
\]
Moreover $0\le i\le\min(b,c)$, so \eqref{eq:c1} holds. Conversely, if $(a,b,c,d)$ satisfies \eqref{eq:c1}, then $y=c-i$, $z=y+d$, and $x=z+b$ are the only possible values. They satisfy \eqref{eq:gt}, because $q-y=b-i\ge0$, $x-q=d+i\ge0$, and $p+q-x=a\ge0$. They also satisfy $b\ge q-y$.

Suppose that $b<q-y$, and put $j=q-y-b\ge1$. Then $a=p+q-x+j$, $c=y$, $b+c+j=q$, and
\[
 a+d-2j=p+q-x+z-y-j=p+q-y-b-j=p .
\]
Here $a-j=p+q-x\ge0$ and $d-j=z-y-j=z+b-q=x-q\ge0$, so \eqref{eq:c2} holds. Conversely, if $(a,b,c,d)$ satisfies \eqref{eq:c2}, then $y=c$, $z=y+d$, and $x=z+b$ are the only possible values. They satisfy \eqref{eq:gt}, because $q-y=b+j\ge0$, $x-q=d-j\ge0$, and $p+q-x=a-j\ge0$. They also satisfy $b<q-y$.

For given $(p,q)$ a quadruple cannot satisfy both \eqref{eq:c1} and \eqref{eq:c2}, because $p\ge a+d$ in the first case and $p<a+d$ in the second. So the map is a bijection.
\end{proof}

\section{The involutions}\label{sec:explicit}
The sets $\C(p,q)$ are invariant under $(a,b,c,d)\mapsto(d,b,c,a)$ and under $(a,b,c,d)\mapsto(a,c,b,d)$. Hence Lemma~\ref{lem:comp} gives two canonical involutions.

\begin{corollary}\label{cor:explicit}
For a walk $w$ with statistics $(a,b,c,d)$ let $\alpha(w)$ and $\beta(w)$ be the unique walks in the connected component of $w$ with statistics $(d,b,c,a)$ and $(a,c,b,d)$, respectively. Then $\alpha$ and $\beta$ are commuting involutions with the properties in Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
Both $\alpha\beta(w)$ and $\beta\alpha(w)$ are the unique walk in the component of $w$ with statistics $(d,c,b,a)$. The other claims are clear.
\end{proof}

The walk $\alpha(w)$ can be computed directly. The operator $e_1$ replaces the last unmatched step with ordinate increment $-1$ by the step before it in the crystal ($\SE$ by $\N$, or $\Ss$ by $\NW$), and $f_1$ replaces the first unmatched step with ordinate increment $+1$ by the step after it. The operators $e_2$ and $f_2$ do the same for the abscissa. Applying $e_1$ and $e_2$ as long as possible gives the highest weight element $u$ of the component, a walk with $a=b=0$. The proof of Lemma~\ref{lem:comp} gives the parameters $x,y,z$ of the tableau in $B(p,q)$ with statistics $(d,b,c,a)$. Apply $e_1$ and $e_2$ to this tableau until the highest weight tableau is reached. The corresponding operators $f_1$ and $f_2$, applied to $u$ in the reverse order, give $\alpha(w)$. No step changes its class. For example, the component of the walk $\N\,\N\,\E$ is isomorphic to $B(2,1)$ and has $15$ elements. In it $\alpha$ exchanges
\[
 \SE\,\N\,\NW\ \text{ with statistics }(0,1,0,2)\qquad\text{and}\qquad \W\,\W\,\Ss\ \text{ with statistics }(2,1,0,0).
\]

We checked Theorem~\ref{thm:formula}, Lemma~\ref{lem:comp}, and the description of the components by computer for all class sequences of length at most $7$.

\section{The formal proof}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{a7df3b4bc1fa9d5ff0bae3474d35e551f2ea7379}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are the following, with some symbols written in ASCII.
{\small
\begin{verbatim}
theorem double_tandem_involution :
  exists f : Walk -> Walk, Function.Involutive f /\ forall w,
    (f w).map Step.cls = w.map Step.cls /\
    0 - xmin (f w) = yend w - ymin w /\
    yend (f w) - ymin (f w) = 0 - xmin w /\
    0 - ymin (f w) = 0 - ymin w /\
    xend (f w) - xmin (f w) = xend w - xmin w

theorem cnt_formula (t : List Bool) (v : Quad) (n : Nat)
    (hn : v.1 + v.2.1 + v.2.2.1 + v.2.2.2 < n) :
  cnt t v = sum p in range n, sum q in range n,
              cnt t (0, 0, q, p) * ind p q v
\end{verbatim}
}
Here \texttt{Walk} is the type of lists of steps, walks start at the origin, and \texttt{xmin} and \texttt{ymin} are defined as minima over all partial sums, including the empty sum. \texttt{cnt t v} is $D_t(a,b,c,d)$ for $v=(a,b,c,d)$, and \texttt{ind p q} is the indicator function of $\C(p,q)$, so \texttt{cnt\_formula} is Theorem~\ref{thm:formula}. The theorem \texttt{double\_tandem\_involution'} is the second part of Theorem~\ref{thm:main}, and \texttt{quad\_spec} relates the quadruple to the four statistics.

The formal proof does not use crystals. It proves Theorem~\ref{thm:formula} by induction on the length. Adding a first step changes the quadruple by a simple rule, and one has to show that the steps of class $1$ transform the indicator function of $\C(p,q)$ into the sum of the indicator functions of $\C(p+1,q)$, $\C(p-1,q+1)$, and $\C(p,q-1)$, and that the steps of class $2$ transform it into the sum for $\C(p,q+1)$, $\C(p+1,q-1)$, and $\C(p-1,q)$, where terms with a negative parameter are omitted. This is a finite case distinction in linear integer arithmetic (\path{TandemLocal.lean}). The rest is in \path{TandemMain.lean}, which also uses one general lemma on involutions from \path{ThreeRowMain.lean}. The file \path{Check/Tandem.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The formal proof gives the existence of the involutions. The description by crystals in Corollary~\ref{cor:explicit} is not formalized.

A search on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) found no proof of the conjecture other than the removed record mentioned in the introduction.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}